\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Symmetric fractional polymorphisms of a single bounded binary cost},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\zero}{\mathbf 0}
\newcommand{\mean}[1]{\overline{#1}}
\newcommand{\norm}[1]{\lVert #1\rVert_1}

\begin{document}
\title[Symmetric fractional polymorphisms]{Symmetric fractional polymorphisms of a single bounded binary cost}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 28, 2026}
\thanks{\textbf{AI disclosure.} AI systems developed the mathematical arguments and wrote the proofs and source under the contributor's supervision.
OpenAI ChatGPT supplied the initial dyadic example, an earlier prime-set construction, and arguments for comparisons and symmetric terms.
OpenAI Codex developed the binary cost, classification and stability estimates, prepared the manuscript, checked the literature and supplied finite tests and a partial Lean verification.
The proofs have not been independently refereed.}

\begin{abstract}
    We answer negatively a question of Viola about fully symmetric fractional polymorphisms on infinite domains.
    One bounded rational-valued binary cost on a countable domain admits the midpoint but no fully symmetric ternary fractional polymorphism, even with arbitrary probability laws.
    For any set of primes we realize exactly the arities whose prime divisors belong to that set, using the same cost formula on different dense subsets of the unit square.
    We classify all improving laws as random weighted means and prove a stability estimate independent of arity.
    For the particular pair of operations on the rationals specified by Viola we obtain a positive result, with a uniform distribution on at most $n$ operations in arity $n$.
    This support bound is sharp when hard constraints are allowed.
\end{abstract}
\maketitle

\section{The question and the example}

For a finite domain and rational costs taking only finite values, one fully symmetric binary fractional polymorphism implies the existence of fully symmetric fractional polymorphisms of every arity \cite[Theorem~5]{KTZ}.
Viola asks in \cite[Sec.~9.1, pp.~129--130]{Vi} whether this implication extends to arbitrary domains and suggests allowing probability laws with arbitrary support.
We will give a negative answer even for a single bounded cost.
The particular pair of operations proposed in the same passage does give a positive answer.

Here is the cost.
Let $H$ be an additive subgroup of $\Q$ containing $1$, and put
$$
    A=H\cap[0,1],\qquad D=A^2 .
$$
For $x=(a,b)$ and $y=(c,d)$ in $D$ write $t_+=\max(t,0)$ and define
\begin{equation}\label{eq:cost}
    \begin{split}
        R(x,y)&=|b-c|+(b-a-d)_+,\\
        f(x,y)&=4R(x,y)+a-c .
    \end{split}
\end{equation}
This is the restriction of a convex piecewise linear function.
Its values lie in $[-1,8]\cap\Q$, since $a+4(b-a-d)_+\le4$.
Adding one gives a nonnegative cost with exactly the same improving probability laws.

\subsection*{Conventions}
A cost of arity $l$ on $D$ is a map $p:D^l\to\R\cup\{+\infty\}$.
An $n$-ary fractional polymorphism of a family of costs is a random operation $G:D^n\to D$ such that for every cost $p$ of the family and every list of $n$ columns $x^1,\ldots,x^n\in D^l$,
\begin{equation}\label{eq:improve}
    \E p\big(G(x^1,\ldots,x^n)\big)
        \le \frac{1}{n}\sum_{j=1}^n p(x^j).
\end{equation}
On the left we apply the \emph{same} realization of $G$ to every row of the matrix of columns.
We also say that $G$ improves $p$.
We use countably additive probability, with measurable evaluations and well-defined expectations.
All random variables in the main example are bounded.
A point mass at one operation gives a deterministic fractional polymorphism.

Full symmetry means invariance under permutations of the arguments, with multiplicities retained.
We require the equality almost surely for each input and permutation.
On a countable domain these equalities hold simultaneously off one null set.
Invariance in distribution alone would allow a uniformly chosen projection in every arity.
We use \emph{symmetric} below to mean fully symmetric.
The finite-support convention of \cite[Definitions~1.4.7 and 1.4.8]{Vi} also requires rational weights.
Our witnesses for the permitted arities in Theorem~\ref{thm:main} are deterministic.

For $w\in A$ write $w\in M_H$ if $wH\subseteq H$.
We use coordinatewise vector addition and scalar multiplication on pairs.

\begin{theorem}\label{thm:main}
    Let $n\ge1$.
    The fractional polymorphisms of \eqref{eq:cost} are precisely the laws of operations
    \begin{equation}\label{eq:weighted}
        G(x^1,\ldots,x^n)=\sum_{j=1}^n W_j x^j,
        \qquad
        W_j\in M_H,\quad \sum_j W_j=1,\quad \E W_j=1/n .
    \end{equation}
    The representation holds simultaneously on all inputs almost surely.
    In particular every improving law is concentrated on a countable set of operations.

    A symmetric fractional polymorphism exists exactly when $(1/n)H\subseteq H$.
    If it exists it is almost surely the ordinary arithmetic mean.
    For every set $S$ of primes one can take $H$ dense in $\R$ so that the resulting arities are exactly
    \begin{equation}\label{eq:spectrum}
        \{n\ge1:\text{every prime divisor of }n\text{ belongs to }S\}.
    \end{equation}
\end{theorem}

Taking $H=\Z[1/2]$ gives a deterministic idempotent midpoint and excludes arity three.
In fact the permitted arities are precisely the powers of two.
Taking $S$ to consist of all primes up to $N$ shows that no finite list of arities suffices to test existence in every arity, even within this family of single binary costs.
We make no claim that \eqref{eq:spectrum} exhausts the possible sets for other costs.

\subsection*{Background and a short counterexample}
The finite-domain theorem requires the distinction between finite values and a finite domain.
See \cite{TZ} for the role of the binary condition in the classification for finite-valued languages.
If $+\infty$ is allowed, Example~5 of \cite{KTZ} already separates arities two and three on a directed three-cycle.
The following variant illustrates the effect of an incomplete domain without any infinite value.

\begin{example}\label{ex:cycle}
    Let $D'$ be the nonnegative triples of dyadic rationals summing to one.
    Put $s(a,b,c)=(b,c,a)$ and $p(x,y)=\norm{sx-y}$, where the norm here is the sum of absolute values.
    The midpoint improves $p$ by convexity.
    The three columns
    $$
        (x,sx),\quad (sx,s^2x),\quad (s^2x,x)
    $$
    all have cost zero.
    A symmetric operation gives the same output $z$ on the two rows.
    But $p(z,z)>0$ for every $z\in D'$, since the only fixed point in the real simplex has all entries $1/3$.
    A strictly positive random variable cannot have expectation zero.
    Here $\inf_{z\in D'}p(z,z)=0$ and the obstruction disappears on completing the simplex.
\end{example}

One can add the ordinary $\ell_1$ distance to the cost family of Example~\ref{ex:cycle} without losing the midpoint.
This shows the role of completeness in the two-point result of \cite{Rec}.
An operation on empirical measures supplied by such a reconstruction would give equal outputs on the two rows of the example because their empirical laws coincide.

Theorem~\ref{thm:main} uses a different mechanism.
The term $a-c$ in \eqref{eq:cost} cancels around closed walks.
The remaining nonnegative terms first force the operation to act on the two coordinates in the same way, then force additivity.
The same walks give a quantitative statement even when \eqref{eq:improve} holds only up to an error.

The dual encoding of Cohen et al.~\cite[Theorems~1 and 2]{Coh} relates fractional polymorphisms of a finite language to those of a binary encoding using consistency relations.
Here a single finite-valued function enforces both consistency and the law of the weights.
Related questions about which arities force symmetric operations in a clone are studied for small finite domains in \cite{BM}.
Peng and Wu \cite[Lemma~2.1]{PW} give a prime-divisor criterion for the arities $l\ge3$ of weak near-unanimity polymorphisms on a finite core expanded by its singleton relations, assuming such a polymorphism exists.
In that setting the forbidden primes are bounded by the size of the core.
In our examples full symmetry is required, the domain is countably infinite, and the set of forbidden primes can be arbitrary.
For other infinite-domain settings see \cite{SV} on expressibility, \cite{BSL} on measures on operations, \cite{VZ} on promise problems and \cite{BBS} on temporal valued structures.
Our examples use arithmetic on a countable set and do not assume invariance under all order automorphisms.

\section{How the cost determines the operation}

An input to $G$ on $D$ will be written as a pair $X=(a,b)$ of rows in $A^n$.
Set
$$
    G(a,b)=(U(a,b),V(a,b)),\qquad
    \mean a=\frac1n\sum_{j=1}^n a_j,\qquad
    h(a,b)=\E U(a,b)-\mean a.
$$
Write $\zero,\one$ for the constant rows of zeros and ones.
For $\varepsilon\ge0$ we say that $G$ improves $f$ up to $\varepsilon$ if \eqref{eq:improve} holds with $\varepsilon$ added to the right for every input.
The output may even be in the real unit square, using \eqref{eq:cost} there.

\begin{lemma}\label{lem:walk}
    Draw an arrow
    \begin{equation}\label{eq:arrow}
        (a,b)\to (b,d)\qquad\text{when}\qquad b\le a+d
    \end{equation}
    with the inequality interpreted coordinatewise.
    If $G$ improves $f$ up to $\varepsilon$, then $|h(X)|\le 3\varepsilon$ for every vertex $X$ and
    $$
        \E R(G(X),G(Y))\le\varepsilon
    $$
    for every arrow $X\to Y$.
\end{lemma}

\begin{proof}
    On the inputs of an arrow the $R$ terms vanish in every position.
    Thus \eqref{eq:improve} with error gives
    \begin{equation}\label{eq:walk}
        4\E R(G(X),G(Y))+h(X)-h(Y)\le\varepsilon.
    \end{equation}
    Any two vertices $(a,b),(c,d)$ are joined by a walk of length three.
    Indeed take $t=\max(b,c)$ coordinatewise and use
    $$
        (a,b)\to(b,t)\to(t,c)\to(c,d).
    $$
    The middle step uses $t\le b+c$.
    It follows that $h(X)-h(Y)\le3\varepsilon$ for arbitrary $X,Y$.
    Since $h(\zero,\zero)\ge0$ and $h(\one,\one)\le0$, this proves the first assertion.
    Applying the bound in reverse to the endpoints of an arrow in \eqref{eq:walk} gives the second.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
    Let $G$ improve $f$ exactly.
    Lemma~\ref{lem:walk} gives $h=0$ and $R(G(X),G(Y))=0$ almost surely on every arrow.
    The input set is countable, so these assertions about the outputs hold simultaneously outside one null set.
    In particular, whenever $b\le a+d$,
    \begin{equation}\label{eq:output}
        V(a,b)=U(b,d),\qquad V(a,b)\le U(a,b)+V(b,d).
    \end{equation}

    Put $T(b)=U(b,\one)$.
    Taking $d=\one$ in the first identity gives $V(a,b)=T(b)$ for all $a,b$.
    Taking $a=\one$ gives $U(b,d)=T(b)$ for all $b,d$.
    Moreover $\E T(b)=\mean b$.
    Consequently
    $$
        T(a+d)\le T(a)+T(d)\qquad(a+d\le\one).
    $$
    Both sides have the same expectation.
    We conclude, simultaneously almost surely, that
    \begin{equation}\label{eq:add}
        T(\zero)=0,\quad T(\one)=1,\quad
        T(a+d)=T(a)+T(d)\quad(a+d\le\one).
    \end{equation}
    The endpoint identities follow from the range and the expectations.

    Fix a realization satisfying these identities.
    For the $j$th unit row $e_j$ set $W_j=T(e_j)$.
    If $x=p/q\in A$ is in lowest terms, $1/q\in H$ by B\'ezout's identity applied to $p,q$.
    Adding $e_j/q$ repeatedly in \eqref{eq:add} gives
    $$
        T(xe_j)=pT(e_j/q)=xW_j .
    $$
    Hence $T(a)=\sum_j W_j a_j$, the coefficients are nonnegative and sum to one, and $W_jA\subseteq H$.
    Every member of $H$ is an integer plus an element of $A$, so $W_jH\subseteq H$.
    Finally $\E W_j=1/n$.
    Conversely any law in \eqref{eq:weighted} takes its values in $D$ and improves $f$ by convexity for each fixed weight vector followed by expectation.
    The weight vectors belong to the countable set $A^n$.

    Under full symmetry the $T(e_j)$ are equal almost surely and hence each is $1/n$.
    Conversely the uniform weight vector works if $(1/n)H\subseteq H$.

    To realize \eqref{eq:spectrum}, let $H_S$ consist of the rationals whose reduced denominators have exponent at most one at every prime outside $S$.
    This is an additive subgroup by taking least common multiples.
    It contains $1/p$ for every prime $p$, so it is dense.
    Division by $n$ preserves $H_S$ if every prime divisor of $n$ lies in $S$.
    If $p\mid n$ and $p\notin S$, then $1/p\in H_S$ but $1/(np)\notin H_S$.
    This also handles $S=\varnothing$ with a countably infinite domain.
\end{proof}

\begin{remark}\label{rem:support}
    For arbitrary supports it matters whether full symmetry holds almost surely or only at operations of positive mass.
    Compare the expectation and the sum over point masses in \cite[Definitions~7.4.1--7.4.5]{Vi} with the Borel probability convention of \cite[Sec.~6]{BSL}.
    Countability of the positive atoms alone does not prove that they carry all the mass.
    In Theorem~\ref{thm:main} we first prove concentration without assuming symmetry, so requiring symmetry only at positive atoms also suffices under the expectation convention.
    Even if one uses a sum over positive atoms for improvement, the cost $f$ as written forces their total mass to be one.
    Indeed all input columns may be taken equal to the minimizing pair $((0,1),(1,1))$ of cost $-1$.
    If the atoms have mass $M$, their contribution is at least $-M$, so $-M\le-1$.
    This last observation uses the unshifted cost.
\end{remark}

\begin{remark}\label{rem:boolean}
    To exclude arity three for dyadic outputs one only needs the rows in $\{0,1\}^3$.
    These rows are closed under the maxima in the walk and the sums allowed in \eqref{eq:add}.
    Thus $T(\one)=T(e_1)+T(e_2)+T(e_3)$, while symmetry makes the summands equal.
    More generally the same Boolean tests force $T(e_j)=1/n$ in every arity.
    For a general subgroup this is only a necessary condition, since division by $n$ must preserve all of $H$.
\end{remark}

\section{Stability independent of arity}

On a dense subgroup one can approximate an unavailable mean as closely as desired.
We show that every approximately improving symmetric operation has to approximate this same mean.
The estimate is uniform over inputs, with the expectation taken separately at each input.
We write $\norm{Z}=\E|Z|$ for a real random variable.

\begin{theorem}\label{thm:stable}
    Let $G=(U,V)$ be symmetric, take values in $[0,1]^2$ and improve $f$ up to $\varepsilon$ on $D$.
    For every $n\ge1$ and all $a,b\in A^n$ one has
    \begin{equation}\label{eq:stable}
        \max\big\{\norm{U(a,b)-\mean a},\norm{V(a,b)-\mean b}\big\}
        \le157\varepsilon .
    \end{equation}
\end{theorem}

\begin{proof}
    Retain $T(b)=U(b,\one)$.
    The arrow from $(a,b)$ to $(b,\one)$ and Lemma~\ref{lem:walk} give
    $\norm{V(a,b)-T(b)}\le\varepsilon$.
    Comparing $U(a,b)$ and $T(a)$ to $V(\one,a)$ in the same way gives
    \begin{equation}\label{eq:T}
        \norm{U(a,b)-T(a)}\le 2\varepsilon,\qquad
        |\E T(a)-\mean a|\le 3\varepsilon .
    \end{equation}

    \emph{Partial sums.}
    Let $b=a+d\le\one$ and put $Z=T(b)-T(a)-T(d)$.
    On the arrow from $(a,b)$ to $(b,d)$ the positive part of
    $V(a,b)-U(a,b)-V(b,d)$ has expectation at most $\varepsilon$.
    The substitutions for the three outputs cost at most $\varepsilon,2\varepsilon,\varepsilon$, respectively, in $L^1$.
    Consequently $\E Z_+\le5\varepsilon$.
    Equation~\eqref{eq:T} gives $|\E Z|\le9\varepsilon$, and hence
    $$
        \norm{Z}=2\E Z_+-\E Z\le19\varepsilon .
    $$

    \emph{Equal sums.}
    If $a+b=c+d$, their common sum may leave the unit cube.
    Put $p=(a-c)_+$, $q=(c-a)_+$, $v=\min(a,c)$ and $w=\min(b,d)$ coordinatewise.
    All four rows belong to $A^n$, and
    $$
        a=p+v,\quad b=q+w,\quad c=q+v,\quad d=p+w.
    $$
    Applying the preceding bound four times and cancelling the common terms gives
    \begin{equation}\label{eq:equal}
        \norm{T(a)+T(b)-T(c)-T(d)}\le76\varepsilon .
    \end{equation}

    \emph{Boolean rows.}
    Write $\Delta(x)=\norm{T(x)-\mean x}$ and $B=\sup_{u\in\{0,1\}^n}\Delta(u)$.
    Both endpoint errors are at most $3\varepsilon$ by \eqref{eq:T} and the range of $T$.
    Given a Boolean row $u$ with $k$ ones, take a permutation $u'$ of it whose support has the smallest possible overlap with that of $u$.
    If $2k\le n$ the supports are disjoint, and otherwise their union is all positions.
    Thus $u+u'=v+w$ with $v,w$ Boolean and $w$ either $\zero$ or $\one$, by taking coordinatewise maximum and minimum in the appropriate order.
    Since $T(u)=T(u')$ almost surely, \eqref{eq:equal} implies
    $$
        2\Delta(u)\le B+3\varepsilon+76\varepsilon .
    $$
    Taking the supremum gives $B\le79\varepsilon$.

    \emph{All rows.}
    For $x\in A^n$ take $u_j=\one_{\{2x_j\ge1\}}$ and $y=2x-u$.
    Then $u$ is Boolean and $y\in A^n$, including at the endpoints of the interval.
    Let $L=\sup_{x\in A^n}\Delta(x)\le1$.
    Applying \eqref{eq:equal} to $x+x=y+u$ yields
    $$
        2\Delta(x)\le L+B+76\varepsilon,\qquad L\le155\varepsilon .
    $$
    The estimates comparing $U,V$ with $T$ now prove \eqref{eq:stable}.
\end{proof}

\begin{corollary}\label{cor:grid}
    On the dyadic domain take $n=3$ and require outputs in $\{0,1/N,\ldots,1\}^2$, with $N$ a power of two.
    The infimum $\varepsilon_N$ of uniform improvement errors of symmetric random operations with these outputs satisfies
    $$
        \frac{1}{471N}\le \varepsilon_N\le \frac{11}{N}.
    $$
    Without the grid restriction the infimum is zero and is not attained.
\end{corollary}

\begin{proof}
    At the row $e_1$ the mean $1/3$ has distance $1/(3N)$ from the grid.
    Theorem~\ref{thm:stable} gives the lower bound.
    For the upper bound round each coordinate of the mean to the nearest grid value, resolving ties by the smaller value.
    This is symmetric.
    The exact mean improves the real extension of $f$ by convexity.
    Changing each of the four scalar arguments by at most $\delta$ changes $f$ by at most
    $4(2\delta+3\delta)+2\delta=22\delta$.
    Take $\delta=1/(2N)$ and then let $N$ tend to infinity.
    Theorem~\ref{thm:main} excludes attainment.
\end{proof}

\section{The two operations in Viola's question}\label{sec:plh}

The example in \cite[pp.~129--130]{Vi} uses the following precise convention on $\Q$.
Define a comparator $C=(\min_0,\max_0)$ by
\begin{equation}\label{eq:compare}
    C(x,y)=
    \begin{cases}
        (\min(x,y),\max(x,y)) & xy>0,\\
        (0,0) & xy\le0 .
    \end{cases}
\end{equation}
In particular both outputs are zero when exactly one input is zero.
This convention is essential in the following argument.
We do not infer a result for other operations from the word bisubmodular.

\begin{theorem}\label{thm:plh}
    Suppose every cost of a language on $\Q$ is improved by the fair choice of $\min_0$ and $\max_0$.
    For every $n\ge1$ the language has a symmetric fractional polymorphism given by the uniform choice of $n$ deterministic operations.
    One binary cost in the class already requires at least $n$ operations in the support of any finite witness.
\end{theorem}

\begin{proof}
    For a row $x$ of length $n$ define $s_j(x)$ to be its $j$th order statistic if all entries are strictly positive or all are strictly negative.
    In every other case let $s_j(x)=0$.
    Each $s_j$ is symmetric.
    We show that choosing $j$ uniformly improves every cost simultaneously.

    Apply \eqref{eq:compare} to pairs of columns, using the same two positions in all rows.
    The hypothesis says that the sum of column costs cannot increase.
    For an input with finite right side in \eqref{eq:improve}, every intermediate column therefore also has finite cost.
    An infinite right side requires no check for this finite lottery.

    In one sweep compare position one successively with positions $2,\ldots,n$, always putting the first output at position one.
    Repeat the sweep.
    On a row of one strict sign these steps only permute entries.
    On any other row the first position is zero by the end of the first sweep.
    Indeed its sign is unchanged until it meets a zero or an opposite sign, at which time it becomes zero and stays zero.
    The second sweep makes the whole row zero.
    Now run a fixed sorting network, for example $n$ left-to-right sweeps over adjacent pairs.
    On each row of one strict sign this is ordinary sorting.
    Thus the output columns are precisely the evaluations of $s_1,\ldots,s_n$.
    Divide their total cost by $n$.

    For sharpness consider the single binary cost
    \begin{equation}\label{eq:threshold}
        p(x,y)=
        \begin{cases}
            1+x-y & x,y\in\{1,2\},\ x\le y,\\
            +\infty & \text{otherwise}.
        \end{cases}
    \end{equation}
    Ordinary minimum and maximum preserve the order relation and the sum of the two costs on feasible inputs.
    Hence the hypothesis holds.
    Let $r_k$ be the row with $k$ initial twos and $n-k$ ones, for $0\le k\le n$.
    For any improving random operation write $Z_k=G(r_k)$.
    The tests with rows $r_k,r_{k+1}$ imply almost surely that $Z_k,Z_{k+1}\in\{1,2\}$ and $Z_k\le Z_{k+1}$.
    Just one input column has cost zero and the others have cost one, so
    $$
        \Prob(Z_k<Z_{k+1})\ge 1/n .
    $$
    These $n$ events are pairwise disjoint up to null sets, hence each has probability exactly $1/n$.
    A finite law needs at least $n$ atoms.
    For a symmetric law this even determines the restriction to $\{1,2\}^n$ as a uniform choice of the $n$ threshold operations.
\end{proof}

A cost on $\Q$ is piecewise linear homogeneous (PLH) in the sense of \cite{BMV} if the graph of its finite part is first-order definable over $(\Q,<,1,(c\cdot)_{c\in\Q})$.
In particular \eqref{eq:threshold} is PLH, as its finite graph is the set of three explicitly specified rational triples.

\begin{corollary}\label{cor:plh}
    For a PLH language of finite signature satisfying the hypothesis of Theorem~\ref{thm:plh}, the valued constraint satisfaction problem is solvable in polynomial time.
\end{corollary}

\begin{proof}
    The operations in Theorem~\ref{thm:plh} have rational probabilities and finite support in every arity.
    Apply \cite[Proposition~7.1]{BMV}.
\end{proof}

If an individual cost $p$ is finite at the all-zero tuple, comparing any feasible tuple with that tuple already gives $p(0,\ldots,0)\le p(x)$.
Thus for a language of everywhere finite costs under \eqref{eq:compare}, the same constant operation works in every arity.
The support lower bound concerns the case in which hard constraints are allowed.
The domain of Theorem~\ref{thm:main} is a square of a rational subgroup interval.
That theorem does not settle a binary criterion for arbitrary PLH languages on $\Q$.

\section{Symmetric terms and repeated trials}\label{sec:terms}

Theorem~\ref{thm:plh} gives explicit weights.
There is also a way to pass from symmetric terms to improving laws without an explicit network.
For finite domains the corresponding all-arities implication is Theorem~2 of \cite{KTZ}.
We give a sufficient condition for one prescribed arity on an arbitrary domain.

Fix a family of fractional polymorphisms with finite support and rational weights.
A term uses projections and compositions of operations from their supports.
When we count term operations, two expressions defining the same function count only once.

\begin{theorem}\label{thm:terms}
    Let $n\ge2$.
    Suppose the supports generate symmetric terms of each arity $2,\ldots,n$.
    Alternatively it suffices that they generate one symmetric term of arity $n!$.
    \begin{enumerate}
        \item If each cost is bounded below, there is a symmetric fractional polymorphism of arity $n$ concentrated on at most countably many operations.
        \item If there are only finitely many $n$-ary term operations, there is such a fractional polymorphism with finite support and rational weights, even without the lower bounds.
    \end{enumerate}
    Both statements allow the value $+\infty$.
\end{theorem}

\begin{proof}
    For an $n$-ary operation $g$ consider all expressions
    $$
        g(x_{\sigma(1)},\ldots,x_{\sigma(n)}),\qquad \sigma\in S_n.
    $$
    We need a fixed term on these expressions whose result is symmetric for \emph{every} $g$.
    A symmetric term of arity $n!$ works immediately.
    Under the first hypothesis, group the orders by their last index.
    Recursively combine the orders inside each group using the available symmetric terms of smaller arity, keeping the chosen last index fixed.
    Combine the $n$ group outputs by the symmetric term of arity $n$.
    More explicitly, at a node with a fixed suffix and $j$ remaining indices the $j$ children correspond to the choice of the next index immediately before that suffix.
    At $j=1$ the order is determined.
    Relabelling the inputs permutes the children and relabels the smaller trees.
    Induction proves the required symmetry.

    Expand this expression as a finite tree of operations from the supports, with repeated leaves allowed.
    For each internal node choose a fractional polymorphism assigning positive mass to its intended operation.
    In a trial draw independently at the nodes from these laws, using one draw per node for the whole resulting operation.
    The trial succeeds when all intended choices are made.
    This event has a fixed probability $\eta>0$.
    Start with $g$ the first projection.
    After each trial replace $g$ by the new operation, even on failure, and stop at the first success.
    The final operation is symmetric, and the set of possible finite histories is countable.

    To check improvement fix a cost $p$ and a matrix of columns $X=(x^1,\ldots,x^n)$ with finite input costs.
    For an operation $g$ put
    $$
        J(g)=\frac{1}{n!}\sum_{\tau\in S_n}
            p\big(g(x^{\tau(1)},\ldots,x^{\tau(n)})\big).
    $$
    Before a trial each leaf has this same permutation-averaged cost, since composing with a fixed permutation only reorders the sum.
    At each internal node, conditional on its children, the expected cost is at most the arithmetic mean of their costs.
    Averaging over $\tau$ and working up the tree shows that the conditional expectation of the new $J$ is at most the old $J$.
    Finiteness of the supports ensures that finite input costs stay finite on all histories of positive probability.
    We keep the operation unchanged after stopping.

    Initially $J$ is the right side of \eqref{eq:improve}.
    The probability of still running after $t$ trials is $(1-\eta)^t$.
    At termination all summands in $J$ are equal by symmetry.
    Under the first assertion we subtract a lower bound for $p$ and apply Fatou's lemma.
    This proves \eqref{eq:improve} for the final law.
    An infinite right side is automatic for a cost bounded below.

    Under the second assertion only finitely many operations can be visited, so for each fixed test with finite input costs we again have a finite lower bound on all reachable values.
    For a test with an infinite input cost the output has finite support and the inequality is automatic.
    On reachable nonterminal states the matrix $P$ of transitions on failure has rational entries and row sums $1-\eta$.
    The matrix $Q$ of transitions to final operations on success is rational as well.
    The absorption probabilities are the entries of $(I-P)^{-1}Q$, which are rational.
\end{proof}

For the comparator in \eqref{eq:compare}, iterating $\min_0$ gives symmetric terms of all arities.
The result is the minimum on rows of one strict sign and zero otherwise.
For fixed $n$, terms built from the two comparator outputs return zero or an input entry according only to the weak order of the entries and zero.
There are finitely many such term operations.
Thus Theorem~\ref{thm:terms} also gives existence in this case, while Theorem~\ref{thm:plh} determines the optimal general bound on support size.

\subsection*{Formal verification}
The accompanying Lean file \texttt{E046Arity.lean} verifies the counterexample from Theorem~\ref{thm:main} with $H=\Z[1/2]$.
It checks that the square is countably infinite, the cost is bounded and rational-valued, the symmetric idempotent midpoint improves it, and no symmetric random ternary operation with measurable evaluations does.
For the last assertion the file derives the Boolean tests in Remark~\ref{rem:boolean} on an arbitrary probability space.
In general arity these tests, integrability, range bounds and symmetry on the singleton rows paired with a row of ones force the reciprocal $1/n$ almost surely.
For Theorem~\ref{thm:stable} the file verifies the closing supremum argument given the two doubling estimates.
It also verifies the lower bound on finite support in Theorem~\ref{thm:plh} from the feasibility and improvement tests on the nested rows.
The derivation of the doubling estimates, the classification on the full domain, the comparator construction and Section~5 are outside the formalization.


\begin{thebibliography}{99}

\bibitem{BBS}
    M.~Bodirsky, \'E.~Bonnet and \v Z.~Semani\v sinov\'a, {\it A complexity dichotomy for temporal valued constraint satisfaction problems}, arXiv:2409.07285v2, 2026.

\bibitem{BMV}
    M.~Bodirsky, M.~Mamino and C.~Viola, {\it Piecewise linear valued CSPs solvable by linear programming relaxation}, arXiv:1912.09298v1, 2019.

\bibitem{BSL}
    M.~Bodirsky, \v Z.~Semani\v sinov\'a and C.~Lutz, {\it The complexity of resilience problems via valued constraint satisfaction problems}, Proc. 39th Annual ACM/IEEE Symposium on Logic in Computer Science, 2024, \href{https://doi.org/10.1145/3661814.3662071}{doi:10.1145/3661814.3662071}.

\bibitem{Rec}
    S.~Borzdy\'nski (contributor), {\it Synchronous reconstruction of probability measures from two-point distributions}, preprint, \href{https://hexagonmath.org/2612.10625}{Hexagon 2612.10625}, 2026.

\bibitem{BM}
    Z.~Brady and H.~Mui, {\it Symmetric operations on domains of size at most 4}, arXiv:2102.07329v1, 2021.

\bibitem{Coh}
    D.~A.~Cohen, M.~C.~Cooper, P.~G.~Jeavons, A.~Krokhin, R.~Powell and S.~\v Zivn\'y, {\it Binarisation for valued constraint satisfaction problems}, arXiv:1608.01628v3, 2017.

\bibitem{KTZ}
    V.~Kolmogorov, J.~Thapper and S.~\v Zivn\'y, {\it The power of linear programming for general-valued CSPs}, arXiv:1311.4219v3, 2014.

\bibitem{PW}
    Q.~Peng and P.~Wu, {\it Exact prime spectra of rank logic for finite-domain and valued CSPs}, preprint, \href{https://hexagonmath.org/2612.00676v1}{Hexagon 2612.00676v1}, 2026.

\bibitem{SV}
    F.~M.~Schneider and C.~Viola, {\it An application of Farkas' lemma to finite-valued constraint satisfaction problems over infinite domains}, arXiv:2208.04912v2, 2022.

\bibitem{TZ}
    J.~Thapper and S.~\v Zivn\'y, {\it The complexity of finite-valued CSPs}, arXiv:1210.2987v4, 2016.

\bibitem{Vi}
    C.~Viola, {\it Valued constraint satisfaction problems over infinite domains}, doctoral thesis, Technische Universit\"at Dresden, 2020, \href{https://d-nb.info/1227201745/34}{DNB 1227201745}.

\bibitem{VZ}
    C.~Viola and S.~\v Zivn\'y, {\it The combined basic LP and affine IP relaxation for promise VCSPs on infinite domains}, arXiv:2007.01779v2, 2021.

\end{thebibliography}
\end{document}